\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A fixed norm equation in a totally real multiquadratic field},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries A fixed norm equation in a totally real\\multiquadratic field}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct an infinite totally real multiquadratic field with
decidable membership and an effective list of its elements of
bounded height, in which the integer values of \(Y^2-5X^2\)
form a many-one complete computably enumerable set.
The same equation gives undecidability over every ring between
the full ring of integers and the field, and varying the coefficient
allows the construction to persist over every finite extension.
We keep a prime split until its index is accepted, then adjoin
a square root giving an integral solution and use inertia at
a large new prime to bound the heights of new elements.
An archimedean bound gives smooth ternary and quaternary
quartics with undecidable integral solubility and smooth
integral points at every prime.
Separately, using a fixed-degree \(abc\) inequality, we
prescribe point counts on plane curves by comparing the
primes of odd valuation in three shifted powers.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.

\tableofcontents
\section{Introduction}

Can one decide whether a given ordinary integer is represented
by a fixed binary quadratic form? The answer depends on the
domain of the variables. We give a single algebraic extension
\(L/\Q\) in which one can list all elements of any bounded
height and decide every univariate root problem, yet cannot
decide this binary one. We use \(\mathbb N=\{0,1,\ldots\}\)
and fix an effective algebraic closure of \(\Q\).

\begin{definition}
A field \(L\subseteq\overline{\Q}\) has the effective
Northcott property if an algorithm, given a rational \(B\ge1\),
outputs the complete finite list of elements of \(L\) of
absolute multiplicative Weil height at most \(B\).
A set is many-one complete here if it is computably enumerable
and every computably enumerable set reduces to it by a total
computable map preserving membership in both directions.
\end{definition}

\begin{restated}{th:fixed103c}
There is an infinite totally real multiquadratic field \(L\)
with effective Northcott for which the integer values of
\(N=Y^2-5X^2\) on \(\mathcal O_L^2\) and on \(L^2\)
each form a many-one complete set. The representation
problem is undecidable over every intermediate ring.
For \(r=1,2\), so is integral solubility over \(\mathcal O_L\) of
\[
                     (N-t)^2+\sum_{j=1}^r Z_j(Z_j+1)=0
                     \qquad(t\in\Z).
\]
Every fibre at an integer input is smooth, geometrically integral
and has points over \(\mathbb R\) and smooth points over all
\(\Z_p\). No fibre has an affine line factor over \(\mathbb C\).
\end{restated}

Theorem~\ref{th:persist103} gives a further uniformity.
Choose \(L\) once. For each finite extension \(F/L\)
there is a prime \(a\) for which \(Y^2-aX^2=t\)
is undecidable both over \(F\) and over its ring of
integers. For totally real \(F\) the quartics persist
as well. The positive witnesses use just one ordinary
integer and one quadratic integer from \(L\)
(Corollary~\ref{cor:mixed103}).

Membership in \(L\) follows from the height algorithm, and
integrality is checked on a minimal polynomial. To decide
a univariate problem it suffices to test the finitely many
roots, treating the zero polynomial separately. In particular
two is the least possible number of unknowns for undecidability
over either of these two domains.

\paragraph{Prior work.}
Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} established Diophantine representation
over the integers with unrestricted arity.
Poonen~\cite{Poonen03} used a suitable choice of inverted
primes to obtain undecidability over a large subring of
\(\Q\). Shlapentokh~\cite{Sh103} studied Diophantine
definability in algebraic extensions of totally real fields.
Mart\'inez-Ranero, Utreras and Videla~\cite{MU103}
proved first-order undecidability for the compositum of all
quadratic fields. Our question concerns existential sentences
given by a single equation in a chosen totally real subfield.

The closest comparison is with Ganz~\cite[Theorem~5.2(3)
and Proposition~5.13(2)]{Ganz103}. The algebraic construction
there separates decidable root tests from a three-variable
quadratic system. The binary norm construction in Proposition
5.13(2) uses a transcendental element. We obtain a single
integer-coefficient binary norm equation over an algebraic
extension and require integral witnesses on the positive
instances. We do not address the general classification
of degrees of undecidability in that work.
Bombieri and Zannier~\cite{BZ103} already give Northcott
finiteness for abelian extensions of finite exponent. The
point of the inertia estimate below is a computable cutoff
on the layers containing all elements up to a given height.

\paragraph{How the primes record acceptance.}
A negative input must remain negative through all later
extensions. In the example of Figure~\ref{fig:marks103},
five is a nonsquare at both primes. The valuation of a
nonzero value of \(Y^2-5X^2\) is even at each of them
over \(\Q\). Adjoining \(\sqrt{97}\) makes \(17\)
representable over the field, since
\((\sqrt{97})^2-5\cdot4^2=17\). It leaves the obstruction
at \(617\) intact. The construction for general inputs
must in addition arrange that a late acceptance cannot
introduce an element of small height.
\begin{figure}[htbp]
\centering
\begin{tikzcd}[row sep=2em,column sep=5em]
\Q \arrow[r,hook] \arrow[d] & \Q(\sqrt{97}) \arrow[d]\\
(1,1) \arrow[r] & (2,1)
\end{tikzcd}
\caption{The lower row records residue degrees above
\(17\) and \(617\), in that order. The first prime becomes
inert and the second splits. Future square roots are chosen
locally square at any label that must stay split.}
\label{fig:marks103}
\end{figure}

Theorem~\ref{th:local103c} also supplies quartic models
with smooth geometrically integral reduction at every prime.
In those models an affine space factor is allowed.
These results use no \(abc\) inequality. The variables in the main decision problems range over
extensions of the ordinary integers. In particular,
the proof gives no reduction to three or four ordinary integer
unknowns.

\paragraph{Prescribing the number of points.}
For a second field we study the polynomial \(P\) defined
in \eqref{eq:pair103}. The two questions here are whether
the input can be used directly, and whether one can exclude
all unintended points after adjoining infinitely many
square roots.

\begin{restated}{th:tower103}
Assume the height inequality \eqref{eq:abc103}. Given any
computably enumerable relation
\(\mathcal D\subseteq\Z\times\mathbb N\), one can construct
a decidable totally real multiquadratic field with effective
Northcott such that, at each ordinary input \(e\), the
smooth curve \(P(e,x,Y)=0\) has exactly as many first
coordinates as there are \(k\) with \((e,k)\in\mathcal D\).
Each gives four points, and all field points are integral.
\end{restated}

The polynomial has degree \(2424\) and the smooth completion
has genus \(1815\). It is quartic only in \(Y\).
Corollary~\ref{cor:universal103} gives one field for all
computably enumerable sets. In three and four unknowns
the counting assertion then refers to the distinct values
of a sum of squares. The two constructions share the inertia
estimate. Only the second uses the external height input.

\section[Marked conics]{Marked conics in an effective totally real field}
\label{sec:conics103}

One local obstruction can record a negative answer permanently.
To arrange this for infinitely many inputs, at stage \(i\) we
choose a new prime \(\ell_i\) which splits in the field already
constructed. We keep it split until the enumeration accepts \(i\).
At that time we adjoin a square root which removes the obstruction
at both \(\ell_i\) and \(5\). A lower bound for the height of
every new element makes field membership decidable even if the
enumeration takes arbitrarily long to accept a given input.

Here and below, computability as a subfield refers to a fixed
effective copy of \(\overline{\Q}\). Effective Northcott means
that for each rational \(B\ge1\) one can list all elements of
absolute multiplicative Weil height at most \(B\).
A nontrivial solution of a homogeneous equation means a solution
other than the zero tuple.

\begin{theorem}\label{th:conic103}
Given a computably enumerable set \(\mathcal A\subseteq\mathbb N\),
one can construct an infinite totally real multiquadratic field
\(L\), a decidable subfield of \(\overline{\Q}\) with effective
Northcott, and a computable sequence of distinct primes
\(\ell_i\equiv17\bmod40\), such that the following are equivalent
for every \(i\).
\begin{enumerate}
\item \(i\in\mathcal A\).
\item \(Y^2-\ell_i X=5\) has a solution in \(\mathcal O_L^2\).
\item \(Y^2-\ell_i X^2=5\) has a solution in \(L^2\).
\item The ternary form \(Y^2-5Z^2-\ell_i X^2\) is isotropic over \(L\).
\item The quaternary form
\(Y^2-5Z^2-\ell_i(X^2-5W^2)\) is isotropic over \(L\).
\end{enumerate}
In the last two statements one can equivalently ask for a
nontrivial integral zero. The same equivalence holds for integral
points of each of the smooth affine quadrics
\[
        Y^2-\ell_i XZ=5,\qquad
        Y^2-\ell_i(XZ+W^2)=5.
\]
All the displayed affine equations have smooth projective
closures over \(\Q\). The ring \(\mathcal O_L\) is decidable
as a subset of \(\overline{\Q}\).
\end{theorem}

In particular one can take \(\mathcal A\) computably enumerable
and complete under many-one reductions. This gives undecidability
for one fixed field and for its full ring of integers. In each
of the binary problems the input is the computably selected
coefficient \(\ell_i\). The theorem does not assert that
\(\ell_i\) is a polynomial in \(i\).
No height conjecture or Diophantine representation theorem is
needed.

\subsection{Two criteria for a tower}

We give the criteria separately so that the square roots used in
the construction may also serve other purposes. Write
\(K_{-1}=\Q\). At each stage \(n\ge0\) adjoin to \(K_{n-1}\)
the square roots of a finite list of positive integers
\(d_{n,1},\ldots,d_{n,k_n}\), obtaining \(K_n\). Empty lists
are allowed. Put \(L=\bigcup_n K_n\).

\begin{lemma}\label{lem:inertia103c}
Suppose the lists are computable by stage. At each nonempty stage
\(n\) suppose there is a finite set \(P_n\) of odd primes
\(p>2^n\) unramified in \(K_{n-1}\), such that
\[
 \big(v_p(d_{n,j})\bmod2\big)_{p\in P_n,\ 1\le j\le k_n}
              \quad\text{has rank }k_n\text{ over }\mathbb F_2 .
\]
Then \(L\) is a decidable subfield with effective Northcott,
and \(\mathcal O_L\) is decidable. For any
\(\alpha\in K_n\setminus K_{n-1}\) there is a \(p\in P_n\)
such that
\begin{equation}\label{eq:inertia103c}
                     p\le4\exp(4h(\alpha)),
\end{equation}
where \(h\) is the absolute logarithmic Weil height.
\end{lemma}

\begin{proof}
At an odd rational prime, adjoining square roots of units gives
at most an unramified extension of degree two. After that extension
it suffices to adjoin a square root of the uniformiser to obtain
all the remaining square roots. Thus at any prime in \(P_n\)
with a nonzero row, inertia in \(K_n/\Q\) has order two.
Its nonidentity element changes exactly the signs in that row.
It fixes \(K_{n-1}\). Since the rows span the whole sign space,
these elements generate \(\operatorname{Gal}(K_n/K_{n-1})\),
which has order \(2^{k_n}\). In particular some such element
\(\sigma\) moves \(\alpha\). The group over \(\Q\) is abelian,
so the same element belongs to inertia at every place over the
chosen \(p\).

Normalise the absolute values at \(v\mid p\) by \(|p|_v=p^{-1}\)
and use the usual local degree weights divided by \([K_n:\Q]\).
Since the ramification index is two,
\[
 |\alpha-\sigma\alpha|_v
 \le p^{-1/2}\max(1,|\alpha|_v)\max(1,|\sigma\alpha|_v).
\]
For a local integer this follows by reduction modulo the maximal
ideal. Otherwise apply that reduction to \(1/\alpha\) and use
\(|\sigma\alpha|_v=|\alpha|_v\).
At other finite places omit the factor \(p^{-1/2}\), and at
infinite places use 2 in its place. The product formula for the
nonzero difference gives
\[
              0\le\log2+2h(\alpha)-\tfrac12\log p .
\]
This proves \eqref{eq:inertia103c} even for nonintegral elements.

Given \(B\ge1\), choose \(n_0\) with \(2^{n_0}>4B^4\).
Every element of \(L\) of multiplicative height at most \(B\)
belongs to \(K_{n_0}\). This finite layer is computable.
For degrees \(d\le[K_{n_0}:\Q]\), the primitive integral
minimal polynomial of such an element has all coefficients
bounded by \(2^dB^d\), by expanding the product over its roots
and using the formula for the multiplicative height. Enumerate
these polynomials and test field membership and height at their
roots. The comparisons are effective since the multiplicative
height of an algebraic number is real algebraic. This gives
effective Northcott. For an arbitrary algebraic number take
a rational upper bound on its height in this algorithm.
Integrality is decided by its minimal polynomial.
\end{proof}

\begin{lemma}\label{lem:marks103c}
Suppose all the \(d_{n,j}\) are prime to five. For each \(i\)
let \(\ell_i\equiv17\bmod40\) be prime. Assume the following.
\begin{enumerate}
\item If \(i\notin\mathcal A\), all the \(d_{n,j}\) are squares
in \(\Q_{\ell_i}^\times\).
\item If \(i\in\mathcal A\), the positive square classes used
in the tower generate a class represented by an integer \(d\)
prime to \(5\ell_i\) which is a nonsquare both modulo \(\ell_i\)
and modulo five.
\end{enumerate}
Then all the equivalences of Theorem~\ref{th:conic103} hold.
No condition at five on the square characters of the other
generators is required.
\end{lemma}

\begin{proof}
Write \(\ell=\ell_i\). We have \((5/\ell)=(\ell/5)=-1\)
by quadratic reciprocity. At a negative input each finite layer
embeds into \(\Q_\ell\), and its algebraic integers map to
\(\Z_\ell\). Reducing any of the three affine integral tests
modulo \(\ell\) would make five a square. For the homogeneous
tests, every nonzero pair \((u,v)\in\Q_\ell^2\) satisfies
\[
           v_\ell(u^2-5v^2)=2\min(v_\ell(u),v_\ell(v)),
\]
with \(v_\ell(0)=+\infty\). Indeed after scaling to a primitive
pair the reduction is nonzero. The two sides of
\(Y^2-5Z^2=\ell(X^2-5W^2)\) therefore have incompatible
valuations unless both pairs vanish. Taking \(W=0\) excludes
the ternary form, and taking also \(Z=1\) excludes the affine
conic over \(L\).

At a positive input take \(d\) as in the second condition.
The product \(5/d\) is a square modulo \(\ell\), so choose
\(c\in\Z\) with \(c^2d\equiv5\bmod\ell\). Then
\[
                Y=c\sqrt d,\qquad X=(c^2d-5)/\ell
\]
give the binary integral solution. Put \(Z=1\) and, when
present, \(W=0\) in the other two affine integral tests.

For the conic over the field work in \(K=\Q(\sqrt d)\subseteq L\).
Both \(\ell\) and five are inert and unramified in \(K\).
At the place over \(\ell\), five is a square by lifting a
nonzero square root in \(\mathbb F_{\ell^2}\).
At the place over five the same argument makes \(\ell\) a
square. It is also a square in \(\Q_2\), since
\(\ell\equiv1\bmod8\), and at both real places.
Whenever \(\ell\) is a square, say \(a^2=\ell\), the equation
\((Y-aX)(Y+aX)=5\) is soluble by taking the factors one and
five. At every other odd prime \(p\), the two sets of residues
\(Y^2\) and \(5+\ell X^2\) both have \((p+1)/2\) elements
and meet. The solution is nonsingular since \(p\nmid5\ell\),
so lifts over \(\Q_p\) and hence over every completion of
\(K\) above \(p\).

By the Hasse--Minkowski theorem the ternary form has a
nontrivial zero over \(K\). In fact \(Z\ne0\) at any such
zero, since \(\ell\) has odd valuation at the unramified
prime above it and cannot be a square in \(K\). Divide by
\(Z\) to obtain the required affine field solution.
Taking \(W=0\) gives the quaternary zero. Nontrivial zeros
of the homogeneous forms can be scaled to integral coordinates
in their finite layer. Finally the displayed forms, including
the homogenisations of the affine equations, have full rank
over \(\Q\), proving the smoothness assertions.
\end{proof}

\subsection{Choosing the primes}

\begin{proof}[Proof of Theorem~\ref{th:conic103}]
Fix an enumeration of \(\mathcal A\) with finite computable
stages. At the start of stage \(n\) choose a fresh prime
\[
 \ell_n\equiv17\pmod{40},\qquad
 \ell_n\equiv1\pmod d\quad\text{for every earlier radicand }d .
\]
We use only prime radicands different from two and five.
Choose \(\ell_n\) larger than all earlier primes. Every earlier
radicand is a square modulo \(\ell_n\) by reciprocity.

For each \(i\le n\) seen in the enumeration by this stage and
not already treated, adjoin \(\sqrt d\) for a new prime \(d\)
such that
\[
       d\equiv2\pmod5,\qquad (d/\ell_i)=-1,\qquad
                 d\equiv1\pmod{\ell_j}\quad(0\le j\le n,\ j\ne i).
\]
Require \(d>2^n\) and larger than every prime chosen so far.
The character requirement can be met by prescribing one
nonzero nonsquare residue. Also adjoin at each stage a fresh
prime square root with the same size conditions and radicand
one modulo five and all \(\ell_j\) for \(j\le n\).
This last step ensures that the field is infinite even when
\(\mathcal A\) is finite. Every choice is a search in a
reduced progression, which terminates by the Chinese remainder
theorem and Dirichlet's theorem. In particular computing
\(\ell_i\) requires only a finite simulation of the enumeration.

The primes just adjoined form an identity matrix of parities
in Lemma~\ref{lem:inertia103c} and are unramified in the
earlier fields. A negative label splits at every stage, while
each positive label eventually has its prescribed nonsquare
at both places. Lemmas~\ref{lem:inertia103c}
and~\ref{lem:marks103c} prove the theorem.
\end{proof}

\begin{example}
The prime \(97\) is a nonsquare modulo \(17\) and modulo five.
In \(\Q(\sqrt{97})\), the integral test at \(17\) has
\(Y=4\sqrt{97}\), \(X=91\), since \(16\cdot97-17\cdot91=5\).
For the field test take \(Y=\sqrt{97}/4\), \(X=1/4\), since
\(97-17=5\cdot4^2\). At \(617\) the radicand \(97\) is a
square and five is a nonsquare, so the obstruction survives
in this field. The script \path{verification103/conics103.py}
checks these residues and a finite schedule with two delayed
positive labels. In that schedule \(137\) remains split.
\end{example}

\subsection{One norm equation and quartics with local points}

We can arrange an integral point on the field conic itself.
This change also gives undecidable families for which every
input passes all the local integral tests. Put
\[
       q=1320t+17,\qquad B_1=X^2,\quad B_2=X^2+W^2,
       \qquad C_1'=X,\quad C_2'=X+W^2 .
\]
Here \(t\) is the input. For \(B\) in the displayed list write
\begin{equation}\label{eq:local103c}
 A_B=Y^2-qB-5,\qquad H_B=A_B^2+Z(Z+1).
\end{equation}
Thus the subscript 1 gives three unknowns and 2 gives four.
The total degree four is measured in the unknowns.

\begin{theorem}\label{th:local103c}
One can choose the field and primes of Theorem~\ref{th:conic103}
with \(\ell_i=1320t_i+17\), \(t_i\in\mathbb N\), so that
\[
 i\in\mathcal A
 \quad\Longleftrightarrow\quad
 Y^2-\ell_i X^2=5\ \text{has a point over }R
 \qquad(\mathcal O_L\subseteq R\subseteq L).
\]
For each of the four choices of \(B\), one also has
\[
 i\in\mathcal A\quad\Longleftrightarrow\quad
 H_B(t_i)=0\ \text{has a point over }\mathcal O_L .
\]
For every integer \(t\), each quartic is smooth and geometrically
integral over \(\Q\), has a real point and has a smooth
\(\Z_p\)-point for every prime \(p\). For \(C_1',C_2'\)
every geometric fibre over \(\operatorname{Spec}\Z\) is
smooth and integral. For \(B_1,B_2\) the variety over
\(\overline{\Q}\) is not a product with an affine line.
\end{theorem}

In particular, for a complete \(\mathcal A\) the set of
integer parameters admitting a point is many-one complete
for the quartics over \(\mathcal O_L\) and for the binary
equation at both endpoints. The reduction uses the computable
map \(i\mapsto t_i\). The equations are polynomials in the
parameter, but this map need not be polynomial.

\begin{proof}
Choose each new prime \(\ell_n\) in the progression
\(17\bmod1320\). Require it also to be one modulo every
prime divisor of every earlier radicand. We arrange that
these divisors are prime to \(1320=2^3\cdot3\cdot5\cdot11\).
Reciprocity then gives the required splitting. Increase the
primes strictly, taking each above all earlier prime divisors.
The extra square root ensuring infinite degree at each stage
may still be chosen with prime radicand as before, avoiding
\(1320\).

When \(i\) is accepted use a radicand
\[
                          d=5+\ell_i h^2 .
\]
Choose \(h\) divisible by \(2,3,11\) and one modulo five.
Then \(d\) is prime to \(1320\ell_i\), and it is a nonsquare
modulo both five and \(\ell_i\). At each other prime
\(l=\ell_j\) already chosen we need \(5+\ell_i h^2\)
to be a nonzero square. The equation
\(y^2-\ell_i h^2=5\) has \(l-1\) or \(l+1\) solutions
modulo \(l\), by factoring when \(\ell_i\) is a square
and by the finite field norm otherwise. At most two have
\(y=0\). Thus a suitable residue exists since \(l\ge17\).

Take a prime \(p\equiv1\bmod 20\ell_i\) larger than
\(2^n\), all current labels, and all prime divisors of
previous radicands, including those already used at stage
\(n\). By reciprocity \(-5/\ell_i\) is a square modulo
\(p\). Lift a nonzero root so that \(v_p(d)=1\), and
combine all prescriptions by the Chinese remainder theorem.
For the radicands in each stage the rows given by the new
primes, in order of choice, form an upper triangular matrix
with diagonal one. Hence Lemmas~\ref{lem:inertia103c}
and~\ref{lem:marks103c} still apply. The explicit solution
\((X,Y)=(h,\sqrt d)\) is integral, while a negative input
has no point even over \(L\). This proves the first claim.

For a point of \(H_B=0\) over \(\mathcal O_L\), at every
real embedding we have
\[
                         4A_B^2+(2Z+1)^2=1 .
\]
Thus all conjugates of the algebraic integer \(A_B\) have
absolute value at most \(1/2\). Its norm in a finite layer
forces \(A_B=0\), and \(Z=0\) or \(-1\).
At a negative input reduction modulo \(\ell_i\) would make
five a square. For a positive input take \(Y=\sqrt d\),
\(Z=0\), \(W=0\) when present, and take \(X=h\) for
\(B_1,B_2\) or \(X=h^2\) for \(C_1',C_2'\).

For the local assertions set \(X=0\) and, if present,
\(W=0\). This gives the same curve for every parameter,
\begin{equation}\label{eq:common103c}
             (Y^2-5)^2+Z(Z+1)=0 .
\end{equation}
A real point is \((\sqrt5,0)\). At \(p=2,3,5,11\)
respectively use the nonsingular residues
\((1,0),(1,1),(0,0),(4,0)\).
At any other prime the equation
\[
                 (2Z+1)^2=1-4(Y^2-5)^2
\]
is a double cover with four distinct branch points,
since \(Y^2=9/2,11/2\) gives four distinct geometric
roots. Its smooth completion has genus one and at most
two points at infinity. The Hasse--Weil bound gives
at least \(p+1-2\sqrt p>2\) points on the completion.
A smooth affine point therefore exists. All these
points lift by Hensel's lemma.

For \(C_1',C_2'\), wherever \(q\) is invertible
one can use \(A_B\) in place of \(X\). The resulting
equation is a smooth conic times affine space, also in
characteristic two. Indeed the projective conic
\(a^2+z^2+zu=0\) has no singular point in any
characteristic. At primes dividing \(q\), necessarily
away from \(2,3,5,11\), one has the product of
\eqref{eq:common103c} with affine space. The four simple
roots give smoothness and geometric integrality there.

For \(B_1,B_2\), in characteristic zero, a singular
point would have \(Z=-1/2\), \(A_B=\pm1/2\), and
all derivatives of \(A_B\) zero. The last condition
forces \(A_B=-5\), a contradiction. As a quadratic in
\(Z\) the equation has discriminant
\((1-2A_B)(1+2A_B)\). Its factors are coprime and
squarefree over \(\overline{\Q}\), by the same derivative
calculation. This proves geometric integrality.

Over \(\overline{\Q}\) use the unit
\(u=2A_B+\sqrt{-1}(2Z+1)\), whose inverse is obtained
by changing the sign of \(\sqrt{-1}\). Its fibre at
\(u=c\ne0\) is the quadric
\[
                     Y^2-qB=5+(c+c^{-1})/4.
\]
Choose \(c\) making the right hand side zero. This fibre
has exactly one singular point, the origin. On an affine
product with the affine line, every unit comes from the
other factor since the coordinate ring is a domain.
Consequently the singular locus of each fibre would itself
be a product with the line, impossible here. This also
excludes a product with a nonaffine variety since that
variety would be a closed subvariety of the affine product.
\end{proof}

The positive parameter sets at the two endpoints are
computably enumerable by decidable membership. Their
coincidence on the selected labels suffices for undecidability
at every intermediate ring. No equality at arbitrary parameters
is needed.

\subsection{Fixed coefficients and total degree four}

One more square root at each acceptance allows the input to
enter additively. The local points then have a short proof
over every residue field. Define
\begin{equation}\label{eq:sum103c}
 N=Y^2-5X^2,\qquad
 Q_r(t,X,Y,Z_1,\ldots,Z_r)=(N-t)^2+\sum_{j=1}^r Z_j(Z_j+1)
 \qquad(r=1,2).
\end{equation}

\begin{theorem}\label{th:fixed103c}
The field in Theorem~\ref{th:local103c} can be chosen
so that simultaneously
\begin{align*}
 i\in\mathcal A
 &\ \Longleftrightarrow\ N=\ell_i
       \text{ has a point over } R
       \quad(\mathcal O_L\subseteq R\subseteq L)\\
 &\ \Longleftrightarrow\ Q_r(\ell_i)=0
       \text{ has a point over }\mathcal O_L
       \quad(r=1,2).
\end{align*}
For every \(t\in\Z\), the hypersurfaces \(Q_r(t)=0\)
are smooth, geometrically integral and have no affine
line factor even over \(\mathbb C\). They have a real
point and smooth integral points over every \(\Z_p\).
The polynomials have degree four even counting the input.
For a complete \(\mathcal A\), each set
\(\{t\in\Z:Q_r(t)=0\text{ has an }\mathcal O_L\text{-point}\}\)
is many-one complete.
\end{theorem}

\begin{proof}
For each accepted \(i\) adjoin a further square root of
\[
                         d'=\ell_i+5k^2.
\]
Take \(66\mid k\) and \(k\equiv1\bmod\ell_i\).
Then \(d'\) is prime to \(1320\ell_i\). At the other
current labels \(l\) choose \(k\) with \(d'\) a nonzero
square modulo \(l\). As before, the equation
\(y^2-5k^2=\ell_i\) has at least \(l-1\) solutions
there, with at most two having \(y=0\). At a fresh prime
\(p\equiv1\bmod20\ell_i\) the number \(-\ell_i/5\)
is a square. Impose \(v_p(d')=1\) by the same simple
root lift and use the same size conditions. This preserves
the triangular matrix and all the earlier splitting
conditions at negative labels. The point
\((k,\sqrt{d'})\) proves the positive direction.
At a negative label the even valuation of any nonzero
norm in \(\Q_{\ell_i}\) excludes a solution in \(L\).

Now use the identity
\[
                  4(N-t)^2+\sum_{j=1}^r(2Z_j+1)^2=r .
\]
At every real embedding of a layer containing an integral
solution, \(|N-t|\le\sqrt r/2<1\). The norm argument
forces \(N=t\). Conversely set the \(Z_j\) equal to
zero. This equivalence holds over \(\mathcal O_L\) at
every integer input. Enumerating integral points and using
the reduction on the labels proves completeness.

Over the reals, \(N\) takes every value. At any odd
prime other than five, the reduction of \(N\) represents
every residue by factorisation or surjectivity of the finite
field norm, with zero represented by the origin. At two
take \(X=0,\ Y\equiv t\bmod2\). These points lift with
the help of the unit derivative in \(Z_1\) at \(Z_j=0\).
At five the same argument works for \(t\equiv0,1,4\).
For \(t\equiv2,3\), take \(X=0,\ Z_1=2\) and
\(Y=2,1\), respectively, with any other \(Z_j=0\).
Then \(N-t=\pm2\bmod5\) and \(4Y(N-t)\ne0\bmod5\).

At a complex singular point one would have \(2Z_j+1=0\)
for all \(j\), then \(4(N-t)^2=r\), hence \(X=Y=0\)
by differentiation. This gives \(4t^2=r\), impossible.
For \(r=1\) the proof by the discriminant and the unit
for \(B_1\) applies with \(Y^2-qX^2-5\) replaced by
\(N-t\). Indeed \(t\ne\pm1/2\), and one can choose
\(c\ne0\) with \(t+(c+c^{-1})/4=0\).

For \(r=2\), put \(u,v=(2Z_1+1)\pm\sqrt{-1}(2Z_2+1)\),
respectively. The equation is
\[
                     uv=2-4(N-t)^2 .
\]
The polynomial is primitive and linear in \(v\) over
\(\mathbb C[X,Y,u]\), hence irreducible. Write \(V\)
for this smooth threefold and \(D\) for \(u=0\) on it.
The open complement is \(\mathbb C^\times\times\mathbb C^2\).
The divisor \(D\) is the disjoint union of two copies
of \(\mathbb C^\times\times\mathbb C\), since
\(N=t\pm\sqrt2/2\) is a nonzero level of a split binary
form and \(v\) is free. In ordinary singular cohomology
with rational coefficients the exact sequence of the pair
and the Thom isomorphism give
\[
 0=H^2(V\setminus D)\longrightarrow H^1(D)
 \longrightarrow H^3(V)\longrightarrow H^3(V\setminus D)=0 .
\]
Thus \(H^3(V)\) has dimension two. A product with the
affine line would retract to a smooth affine surface, whose
third cohomology vanishes by the dimension theorem for
smooth affine varieties~\cite[Theorem~7.2]{Milnor103}.
\end{proof}

The restriction to \(\Z\) illustrates exactly where the
proof uses the extension. At a chosen prime \(\ell_i\)
there is never an ordinary integral solution, even at
an accepted index. Indeed the same bound forces \(N=\ell_i\),
which is excluded over \(\Q_{\ell_i}\).

\subsection{Persistence under every finite extension}

A fixed binary form cannot serve unchanged in all finite
extensions. After adjoining \(\sqrt5\), the form \(N\)
represents every field element by factorisation. We can
instead choose the coefficient after specifying the extension.

\begin{theorem}\label{th:persist103}
There is a single field \(L\) satisfying
Theorems~\ref{th:conic103}, \ref{th:local103c}
and~\ref{th:fixed103c} for a complete set with the
following additional properties. For every finite extension
\(F/L\) there is a positive rational prime \(a\) such that
\[
                         Y^2-aX^2=t,\qquad t\in\Z,
\]
has undecidable solubility over every ring
\(\mathcal O_F\subseteq R\subseteq F\).
Both \(F\) and \(\mathcal O_F\) have decidable membership
in \(\overline{\Q}\), and \(F\) has effective Northcott.
Thus the least undecidable arity at either endpoint is two.
If \(F\) is totally real, all conclusions on the two
quartics in Theorem~\ref{th:fixed103c} hold over
\(\mathcal O_F\) with five replaced by \(a\).
The coefficient and the reductions are computable given
a number field \(E\) with \(F=LE\).
\end{theorem}

\begin{proof}
Enumerate number fields \(E_j\) inside the fixed algebraic
closure by primitive elements, with \(E_0=\Q\). Write
\(M_j\) for their normal closures. We use one copy of
the same complete set in each row \(j\). At stage \(n\)
initialise row \(n\), then assign the next label in each
row \(j\le n\). Process all previously untreated acceptances
seen by this stage that now have a label.

Set \(a_0=5\). At initialisation for \(j>0\) choose a
prime \(a_j>17\) above all earlier coefficients, labels,
prime factors of radicands and \(|\Delta_{M_j}|\).
Require every new radicand to avoid all initialised
coefficients and \(2,3,11\). Thus \(a_j\), \(j>0\),
stays unramified in the compositum of \(M_j\) and
every constructed layer.

Choose each label \(\ell\) larger than the current coefficients,
earlier labels, eleven and all prime factors of earlier radicands.
For row zero use the progression of
Theorem~\ref{th:local103c}. For \(j>0\) require complete
splitting in \(M_jK_{n-1}\) and \((a_j/\ell)=-1\).
Indeed \(\Q(\sqrt{a_j})\) is ramified at \(a_j\), so
has trivial intersection with \(M_jK_{n-1}\).
Chebotarev's theorem~\cite{Cheb51} gives the required primes
by taking the nonidentity automorphism on this quadratic
factor and the identity on the other. All searches are
effective by finite splitting tests.

For an accepted label in row \(j\) adjoin the square root of
\[
                             d=\ell+a_j k^2 .
\]
Take \(k\) divisible by \(66\) and all current \(a_h\),
and one modulo \(\ell\). At each other current label
\(l\) impose that \(d\) be a nonzero square. This is
possible by the finite field argument with
\(y^2-a_j k^2=\ell\), since \(l\) is prime to
\(a_j\ell\). Require a new prime
\(p\equiv1\bmod4a_j\ell\) to divide \(d\) exactly
once as in the previous proof, using the same strict
lower bounds. In row zero also perform the step with
\(5+\ell h^2\) from Theorem~\ref{th:local103c}, imposing
\(h\equiv0\bmod a_j\) at all initialised \(j>0\)
and requiring splitting at the other labels in all rows.
For every such step require the new prime also to exceed
all \(|\Delta_{M_j}|\) for \(j\le n\).
All congruences are compatible. The triangular parity
condition persists, and there are infinitely many
acceptances, so no additional roots are needed.

For \(F=LE_j\), at a negative label each finite compositum
\(E_jK_n\) embeds into \(\Q_\ell\). This follows from the
initial splitting at the choice of the label and the local
square conditions thereafter. Even valuation excludes
\(Y^2-a_jX^2=\ell\). At an accepted label the point
\((k,\sqrt d)\) already lies in \(\Z\times\mathcal O_L\).
Every finite extension of \(L\) in the algebraic closure
has the stated form since its finitely many generators
generate a number field over \(\Q\).

For effectiveness fix \(j\) and consider a nonempty stage
\(n\ge j\). At each new prime the field \(M_jK_{n-1}\)
is unramified. In the Galois group of \(M_jK_n/\Q\)
the inertia generator restricts to the identity on \(M_j\)
and to the corresponding sign row on \(K_n\). It is central,
since restriction embeds the group into the product of the
two Galois groups and the second group is abelian.
The independent rows realise all sign choices over
\(M_jK_{n-1}\), hence also over \(E_jK_{n-1}\) in
\(E_jK_n\). Some row moves any given element of
\(E_jK_n\setminus E_jK_{n-1}\). The product formula
in \(M_jK_n\) now gives exactly \eqref{eq:inertia103c}.
For a height bound \(B\), take the cutoff \(n_0\ge j\)
from Lemma~\ref{lem:inertia103c} and enumerate in
\(E_jK_{n_0}\).

Finally for totally real \(F\) the archimedean argument
is unchanged. Scaling \(X\) over \(\mathbb C\) preserves
all geometric assertions. Only the prime \(p=a_j>17\)
requires a new local argument. Put \(X=0\), and set
\(Z_2=0\) if present. The residue equation is
\[
                  (2Z_1+1)^2=1-4(Y^2-t)^2 .
\]
If \(4t^2\ne1\bmod p\), the four roots on the right
are distinct and the genus one bound applies. Otherwise
put \(2Z_1+1=Yw\) and solve \(w^2+4Y^2=8t\).
There are at least \(p-1\) solutions and at most four
with \(Yw=0\). Any other one lifts since the derivative
in \(Z_1\) is nonzero.
\end{proof}

\begin{corollary}\label{cor:mixed103}
For \(F=LE_j\) and the norm equation of
Theorem~\ref{th:persist103}, the same reduction works
with \(X\in\Z\) and \(Y\) restricted to the trace-zero
quadratic integers in \(L\). If \(F\) is totally real,
the same holds for the quartics when each \(Z_h\)
is fixed to zero or is allowed to range over
\(\mathcal O_F\).
\end{corollary}
\begin{proof}
The displayed positive point has \(X=k\in\Z\), and
\(v_p(d)=1\) makes \(\sqrt d\) of degree two and trace
zero. The negative result already holds on the larger
domains. This is a variable quadratic subfield of a
fixed infinite field. The construction gives no
undecidability assertion for any one quadratic number field.
\end{proof}

\section[Exact point counts in a multiquadratic field]{A fixed multiquadratic field with prescribed point counts}
\label{sec:tower103}

The local obstruction in Section~\ref{sec:conics103} suffices
for a decision problem. We now ask for more. Can we prescribe
the number of solutions on smooth curves, make the input a
polynomial parameter, and keep integral points at every
completion? We use a second construction of the field.
The input from the fixed-degree \(abc\) inequality is stated
below. The conic construction is independent of it.

\subsection{Three shifts and a four-sheeted cover}

Use the constants
\[
 m=101,\qquad (a_1,a_2,a_3)=(1,4,9),\qquad
             D_i(t)=t^m+a_i .
\]
For a formal variable \(u\) put \(d_i=u+a_i\) and write
\(S_j\) for the elementary symmetric polynomial of degree
\(j\) in the three \(d_i\). Set
\begin{equation}\label{eq:cover103}
             F(u,Y)=(Y^2-S_2)^2-4S_3(S_1+2Y).
\end{equation}
Take integers \(A,C\) with \(10\mid A,\ A>0,\ C\ge100\)
and \(10\mid C\). For an input \(e\) set
\begin{equation}\label{eq:pair103}
 r=Ae,\qquad B=C+r^2+x^2,\qquad
 J(e,x)=B^3+rB+x,\qquad P(e,x,Y)=F(J(e,x)^m,Y).
\end{equation}
We will choose \(A,C\) explicitly. The small parameters
in the examples are for the algebraic identities only.

\begin{lemma}\label{lem:cover103}
If \(S_3\ne0\), over any field of characteristic zero
the polynomial \(F(u,Y)\) has a root if and only if the
three \(d_i\) lie in the same square class. It then has
exactly four roots. For every integer \(e\), \(P(e,x,Y)=0\)
is a smooth geometrically integral affine curve of total
degree \(24m\), quartic in \(Y\). Its smooth completion has
genus \(18m-3\).
\end{lemma}
\begin{proof}
Choose \(a^2=d_1d_2,\ b^2=d_1d_3,\ c=ab/d_1\). Then
\(c^2=d_2d_3\) and \(abc=S_3\). Expanding gives the
four roots
\[
           a+b+c,\quad a-b-c,\quad -a+b-c,\quad -a-b+c .
\]
Their differences are twice the sums and differences of
two radicals. No two coincide since the \(d_i\) are distinct
and nonzero. An automorphism fixing one root must fix every
radical in that sum. This proves the criterion. The
discriminant in \(Y\) is
\[
          2^{12}(3\cdot5\cdot8)^2 S_3^2 .
\]
Above \(d_i=0\) one has \(Y^2=d_jd_k\) for the two other
indices \(j,k\). The derivative in \(u\) there is
\(-4d_jd_k(d_j+d_k+2Y)\), nonzero since \(d_j\ne d_k\).

The three polynomials \(J^m+a_i\) are monic of degree
\(6m\) in \(x\), pairwise coprime and squarefree.
A repeated root would be an algebraic integer with
\(J_x=0\), whereas \(J_x=6xB^2+2rx+1\) is one modulo
two. This proves smoothness after pullback. The two
square classes of \(d_1d_2,d_1d_3\) over
\(\overline{\Q}(x)\) are independent by their simple zeros.
Thus the displayed four roots are one orbit and monicity
gives geometric integrality. Each of the \(18m\) finite
branch values has inertia of order two, hence contributes
two to the ramification degree. There is no branching at
infinity since the two products have even pole orders
and the residue field is algebraically closed. The genus
follows by Riemann--Hurwitz. The term \(-3u^4\) in
\(F(u,0)\) gives the stated total degree.
\end{proof}

\begin{lemma}\label{lem:pair103}
The map \(J\) is injective on pairs of totally real
algebraic integers. At real arguments it is at least
\(C^3/2\). If \(e\in\Z\), \(x\) is totally real and
\(J(e,x)\in\Z\), then \(x\in\Z\).
\end{lemma}
\begin{proof}
At real arguments \(|J-B^3|\le B^{3/2}+B^{1/2}\).
For two equal values write \(R=\max(B,B')\) at each
embedding. Comparing the cubes gives
\[
          |B-B'|\le 2(R^{3/2}+R^{1/2})/R^2<1 .
\]
For integral arguments the norm forces \(B=B'\).
Now \(|r-r'|\le 2/\sqrt B<1\) at every place over
infinity, so the same reasoning gives \(r=r'\), then
\(x=x'\). In the last assertion \(x\) is integral by
monicity, and injectivity applied to its conjugates
gives rationality.
\end{proof}

\paragraph{External height input.}
For a number field \(K\) set
\(d_K=\log|\Delta_K|/[K:\Q]\). Write \(h\) for absolute
logarithmic Weil height and give a finite place \(v\)
weight \(\lambda_v=\log\mathrm N v/[K:\Q]\), with
\(\operatorname{ord}_v\) an integer valuation. Write
\(N_K(y)\) for the sum of these weights where either
\(y\) or \(y-1\) has nonzero valuation. We use only
the following instance of the fixed-degree inequality
of Alp\"oge, Anonymous and Claude~\cite{ABC103},
with \(n=99\) and \(b=[K:\Q]\).
\begin{equation}\label{eq:abc103}
 h(y)\le 1.01\big(N_K(y)+d_K\big)+C_b,\qquad
 C_b=2^{\,2^{((b+3)!)^{160}\,101^2}}\qquad(y\ne0,1).
\end{equation}
The cited comparison reports concern the external theorem.
We have not rerun its proof or formalised the arguments
here. The use of \(C_b\) below is effective in the
computability sense only.

Let \(R_i(t;K)\) be the sum of \(\lambda_v\) for \(v\nmid30\)
with \(\operatorname{ord}_v D_i(t)\) positive and odd.
For \(tD_i(t)\ne0\) we claim that
\begin{equation}\label{eq:odd103}
                 R_i(t;K)\ge95h(t)-2d_K-2C_b-30 .
\end{equation}
Apply \eqref{eq:abc103} to \(-t^m/a_i\), of height at
least \(mh(t)-\log9\). Away from \(30\) the marked
places are among the zeros and poles of \(t\) and the
zeros of \(D_i(t)\). The zeros and poles of \(t\) have
total weight at most \(2h(t)\), and the places above
\(30\) have weight at most \(\log30\). If \(Z_i\) counts
all zeros of \(D_i(t)\) away from \(30\) once with
these weights, then
\[
  2Z_i-R_i(t;K)\le h(D_i(t))\le mh(t)+\log 10 .
\]
Combining these estimates gives \eqref{eq:odd103},
since \(2m/1.01-4-m=95\).

\subsection{Constructing the field}

Choose \(A=\prod_{p\le10^8}p\) and
\(C=100A\,2^{100000(C_1+100)}\), where \(p\) runs over
primes. Let \(\mathcal D\subseteq\Z\times\mathbb N\)
be computably enumerable. We select a large positive
integer \(s\) for each distinct pair \((e,k)\) in the
enumeration, with
\[
                           s=J(e,w^2),\qquad w\in\Z_{>0}.
\]
We also select auxiliary odd integers \(s\) for the conic
tests of Section~\ref{sec:conics103}. Every \(J(e,x)\)
at ordinary integers is even, since \(B\equiv x\bmod2\).
This will separate the two lists.

\paragraph{Schedule.}
Fix a many-one complete computably enumerable set
\(\mathcal A\subseteq\mathbb N\). At each stage \(j\ge0\)
choose a new prime \(\ell_j>10^{12}\) congruent to
\(17\bmod40\) and to one modulo all odd prime divisors
other than five of previously adjoined radicands. Use
Dirichlet's theorem and make the primes strictly increasing.
Issue a request for each previously untreated \(i\le j\)
seen in \(\mathcal A\) through this stage, and one for each
new distinct pair in \(\mathcal D\). Process these finitely
many requests in a fixed order. Number the requests
\(n=1,2,\ldots\) independently of the stages. The list is
infinite because \(\mathcal A\) is infinite, so its
\(n\)-th term is computable by simulation.

Set \(K_0=\Q\). At request \(n\), with selected integer
\(s=s_n\), adjoin exactly the two roots
\begin{equation}\label{eq:stage103}
 K_n=K_{n-1}\big(\sqrt{D_1(s)D_2(s)},\sqrt{D_1(s)D_3(s)}\big).
\end{equation}
The union will be denoted \(L\). The following requirements
on \(s\) involve only the finite history.
\begin{enumerate}
\item For a conic request at \(i\) take \(s\) odd,
\(s\equiv2\bmod5\), \(s\equiv1\bmod\ell_i\), and
\(s\equiv0\bmod\ell_k\) at every other chosen prime
\(\ell_k\).
\item For a pair request take \(s=J(e,w^2)\) with
\(5\mid w\). Require \(D_1(s),D_2(s),D_3(s)\) to be
nonzero and have the same square class at every chosen
\(\ell_k\), already modulo \(\ell_k\).
\item In either case choose distinct primes \(p_1,p_2\)
above all earlier prime divisors and all currently marked
primes. Require
\begin{equation}\label{eq:large103}
 \log p_i>10^9(100+n+C_{4^n}+d_{K_{n-1}}),\qquad
                   v_{p_i}(D_i(s))=1\quad(i=1,2).
\end{equation}
At \(p_1\) require both four and nine to be non-\(m\)-th
powers. At \(p_2\) require four to be an \(m\)-th power
and nine not to be one. Both primes are one modulo \(m\).
\item Write \(T_{n-1}\) for the primes dividing
\(30\prod_{k<n}\prod_{i=1}^3 D_i(s_k)\). Require
\[
  \log s>10^6\left(100+C_1+
                     \sum_{p\in T_{n-1}}\log p\right)
\]
and \(s\) greater than all earlier selections.
\end{enumerate}
All size conditions can be met using integral upper bounds
on their right sides and powers of two. For example
\(\log|\Delta_{K_{n-1}}|\) may be replaced by the
absolute discriminant, and \(2^{2N}>\exp N\) for \(N>0\).

\paragraph{Residues at previously marked primes.}
We give the estimate also for \(s=J(e,x)\). Modulo a
prime \(p>10^8\) use either \(g(v)=J(e,v)\) or
\(g(v)=J(e,v^2)\), of degree \(k=6\) or \(12\).
The polynomials \(H_i=g^m+a_i\) have pairwise disjoint
zero sets. Each has a simple geometric zero, since
\(Z^m+a_i\) has \(m\) distinct roots and \(g\) has at
most \(k-1\) critical values. Thus every \(H_iH_j\)
with \(i\ne j\) is nonsquare. With the quadratic
character extended by zero, the indicator for three
equal characters away from the roots is
\[
                 \tfrac14\left(1+\sum_{i<j}\chi(H_iH_j)\right).
\]
By the Weil bound~\cite[Theorem~5.41]{LN}, the number
of good residues is at least
\[
         \tfrac14(p-3(2km-1)\sqrt p)-3km>0 .
\]
One may use the bound in terms of the number of distinct
geometric roots, or strip off the square part and charge
its zeros separately. This supplies the second requirement.

\paragraph{Finding the two large primes.}
Use \(g(v)=v\) for a conic request and \(g(v)=J(e,v^2)\)
for a pair request. Take \(E=\Q(\zeta_m)\).
The classes of four and nine are independent modulo
\(m\)-th powers over \(E\), by valuations at two and
three. Kummer theory gives a Galois extension
\(E(4^{1/m},9^{1/m})/E\) of degree \(m^2\).
For \(p_1\) adjoin over \(E\) the splitting field of
\(g(v)+1\). Its degree divides \(12!\), prime to \(m\).
Hence it is disjoint from the Kummer extension over \(E\).
Choose an automorphism fixing the splitting field and
moving both radicals. For \(p_2\) work over
\(E(4^{1/m})\) and adjoin the splitting field of
\(g(v)+4^{1/m}\). Its degree again divides \(12!\).
An automorphism can fix this field and move \(9^{1/m}\).

Extend the respective automorphisms to finite normal
closures over \(\Q\). Chebotarev's theorem~\cite{Cheb51}
gives arbitrarily large rational primes with the required
Frobenius conjugacy classes. Choose a place giving the
specified representative. Outside a finite set these
reductions supply a root of \(g(v)^m+a_i\) modulo
\(p_i\) and the indicated power tests, since all
\(m\)-th roots of unity are fixed. These polynomials
are separable in characteristic zero. For the composite
with \(v^2\) use Lemma~\ref{lem:cover103} and
\(J(e,0)>0\). We may therefore demand simple roots.
All conditions on the primes and residues are checked
by finite searches. No effective Chebotarev bound is
needed. A simple root can be lifted modulo \(p_i^2\)
so the value is divisible by \(p_i\) just once.
Apply the Chinese remainder theorem to these lifts and
all earlier congruences in \(v\), and take a sufficiently
large positive representative. For pair requests we also
require the successive positive integers \(w\) to increase strictly.

\paragraph{The field and the conics.}
The two rows of valuation parities at \(p_1,p_2\) are
\((1,1),(1,0)\). Thus \([K_n:\Q]=4^n\) and
Lemma~\ref{lem:inertia103c} gives an effective Northcott
property and decidable membership in \(L,\mathcal O_L\).
No radicand is divisible by five. Indeed \(s\) reduces to
zero or two and \(m\equiv1\bmod4\). All earlier
radicands are squares at each new \(\ell_j\) by
reciprocity. Future selections preserve splitting there
unless the request is for \(j\) itself. For that request
the residues of \(D_1(s)D_2(s)\) are ten modulo \(\ell_j\)
and three modulo five. Both are nonsquares, since two is
a square and five a nonsquare modulo \(\ell_j\).
Lemma~\ref{lem:marks103c} applies to this same field.

\subsection{Excluding unintended points}

\begin{lemma}\label{lem:rigid103}
Assume \eqref{eq:abc103}. Suppose \(t\in L\) satisfies
\(tD_1(t)D_2(t)D_3(t)\ne0\) and
\[
               D_1(t)D_2(t),\ D_1(t)D_3(t)\in L^{\times2}.
\]
Then \(t\in\Q\). If \(h(t)>1000(C_1+100)\), it is one
of the selected positive integers \(s_n\).
\end{lemma}
\begin{proof}
Suppose first that \(t\notin\Q\) and take the least \(n\)
with \(t\in K_n\). Put \(E=K_{n-1},\ K=\Q(t)\) and
\(H=h(t)\). From \eqref{eq:inertia103c} and
\eqref{eq:large103},
\[
             H>10^7(100+d_E+C_{4^n}).
\]
Write \(r_0=[E(t):E]\le4\). We need the bound
\begin{equation}\label{eq:disc103}
 d_K\le d_{E(t)}\le d_E+2(r_0-1)H+(r_0-1)\log2 .
\end{equation}
For the second inequality let \(D\in E^\times\) be the
discriminant of \(1,t,\ldots,t^{r_0-1}\), and let
\(\mathfrak b\) be the denominator ideal of \(t\) in
\(E(t)\). The module generated over \(\mathcal O_E\)
by the powers is contained in
\(\mathfrak b^{-(r_0-1)}\). Comparing determinants locally
shows that the relative discriminant has norm at most
\[
                   |N_{E/\Q}D|\,(\mathrm N\mathfrak b)^{2(r_0-1)} .
\]
Indeed the larger lattice has discriminant the relative
discriminant times the square of its relative ideal norm.
At each embedding of \(E\) bound each difference of two
conjugates by twice the product of their maxima with one.
The Vandermonde formula gives \eqref{eq:disc103},
including the finite contribution to \(H\). The first
inequality follows from the discriminant tower formula.

For each \(i\), \eqref{eq:odd103} gives \(R_i(t;K)>82H\).
Every element of \(K^\times\) with a square root in \(L\)
belongs to \(\Q^\times K^{\times2}\). Indeed in a finite
elementary abelian layer containing the root its sign
character over \(K\) extends to the group over \(\Q\),
by linear algebra over \(\mathbb F_2\). Divide the root
by a square root of a rational number with the same
character. The quotient is fixed over \(K\).

At a place \(v\nmid30\) record the parities of the
valuations of the two products. They are constant over
all places of \(K\) above a given rational prime, by
the preceding observation and normality of \(K/\Q\).
At a pole of \(t\) the vector is zero. Otherwise
at most one of the three \(D_i(t)\) can have positive
order since their differences are \(3,5,8\) up to sign.
The three possibilities of odd positive order give the
three distinct vectors
\[
                   (1,1),\quad (1,0),\quad (0,1).
\]
Consequently each of the three supports separately is
invariant under conjugation. Choose \(\sigma\) moving \(t\)
in \(K/\Q\). Since \(m\) is odd and all embeddings are
real, \(t^m-(\sigma t)^m\ne0\). Its zeros include the
disjoint union of the three supports, so
\[
           246H<\sum_i R_i(t;K)
              \le h(t^m-(\sigma t)^m)\le202H+\log2 .
\]
This is impossible.

\paragraph{Rational arguments.}
Write \(t=a/b\) in lowest terms with \(b>0\),
\(H=\log\max(|a|,b)>1000(C_1+100)\), and put
\(N_i=a^m+a_i b^m\). At primes dividing \(b\) all
\(N_i\) are units. The positive odd supports counted by
\(R_i(t;\Q)\) are exactly the odd prime exponents of
\(N_i\) outside \(30\), weighted by the logarithm
of the prime. Each has mass at least \(94H\) by
\eqref{eq:odd103}. Their labels in the two products are
the same three nonzero vectors as above.

The two rational square classes of the products are
generated by the classes from \eqref{eq:stage103}.
Indeed the quadratic subfields of a finite multiquadratic
field correspond to products of its generators. The classes
at all requests together are independent by the two
valuation rows at the last request used in any relation.
By the positive masses some generator must occur. Let
\(n\) be the largest index used in either product and set
\(s=s_n,\ h_s=\log s\). For \(i=1,2,3\) write \(U_i\)
for the primes outside \(T_{n-1}\) occurring to odd order
in \(D_i(s)\). These sets are disjoint. The size condition
on \(s\) and \eqref{eq:odd103} give
\[
              \sum_{p\in U_i}\log p\ge93h_s .
\]
At such primes no earlier generator contributes.
The two expressions of the target square classes in
the two new generators form a nonzero \(2\)-by-\(2\)
matrix over \(\mathbb F_2\). On each \(U_i\) the matrix
sends the fixed label of \(i\) to one common label,
possibly zero. No other prime outside \(T_{n-1}\) can
carry a nonzero label for \(t\).

At least one of the three images is nonzero. Comparing
the corresponding \(N_j\) with its prime divisors and
then summing all three supports gives
\[
 \begin{aligned}
       93 h_s&\le101 H+\log10,\\
       282H&\le3(101h_s+\log10)+
                              \sum_{p\in T_{n-1}}\log p .
 \end{aligned}
\]
Thus \(0.9h_s<H<1.1h_s\). Each target label has mass
at least \(94H\), too large to come from \(T_{n-1}\)
alone. It follows that the three source labels map
bijectively to the three target labels. Write \(\pi\)
for this permutation.

At \(p_1\in U_1\), divisibility of \(N_{\pi(1)}\) would
make \(a_{\pi(1)}\) an \(m\)-th power in \(\mathbb F_{p_1}\),
since \(m\) is odd and \(p_1\nmid b\). Hence \(\pi(1)=1\).
At \(p_2\in U_2\) the same argument excludes \(\pi(2)=3\).
The permutation is the identity. All primes of the three
\(U_i\) now divide the same integer
\[
                              a^m-b^m s^m .
\]
If nonzero, the logarithm of its absolute value is at most
\(101(H+h_s)+\log2<279h_s\), less than the mass of
these distinct primes. Therefore \(t=s\).
\end{proof}

Let \(\mathcal D_e=\{k\in\mathbb N:(e,k)\in\mathcal D\}\).
The conic sequence is the one chosen during the construction.

\begin{theorem}\label{th:tower103}
Assume \eqref{eq:abc103}. For every computably enumerable
\(\mathcal D\subseteq\Z\times\mathbb N\), the construction
gives an infinite, decidable, totally real multiquadratic
field \(L\) with effective Northcott. It satisfies the
conic equivalences of Theorem~\ref{th:conic103} for the
chosen complete set. The polynomial \(P\) of
\eqref{eq:pair103} is independent of \(\mathcal D\).
For each \(e\in\Z\) its smooth affine curve has points
over \(\mathbb R\) and \(\Z_p\) for every \(p\), and
\[
 \{(x,Y)\in L^2:P(e,x,Y)=0\}
       =\{(x,Y)\in\mathcal O_L^2:P(e,x,Y)=0\}.
\]
There are exactly \(\#\mathcal D_e\) different first
coordinates, all positive squares in \(\Z\), and exactly
four second coordinates above each. For
\(e\in\mathcal O_L\setminus\Z\) there are no solutions
even in \(L^2\).
\end{theorem}
\begin{proof}
For \(e\in\mathcal O_L\) and \(x\in L\), the value \(t=J(e,x)\)
is at least \(C^3/2\) at every real place. Hence
\(h(t)>1000(C_1+100)\), and all three shifts are nonzero.
Lemmas~\ref{lem:cover103} and~\ref{lem:rigid103}
show that any solution gives \(t=s_n\). Monicity in \(x\) of
\(J(e,x)-s_n\) makes \(x\) integral. Conjugating and using
Lemma~\ref{lem:pair103} gives \(e,x\in\Z\) as required. The odd selections are impossible by parity.
Injectivity recovers the exact pair \(e,w^2\) of a
request, with a different square at every request.
Conversely the two square roots adjoined for this
request give all four values of \(Y\) in \(L\).
They are integral by monicity.

Over \(\mathbb R\) take \(x=0\) and the real square
roots. For \(p\le10^8\), \(p\mid J(e,0)\), so each
\(J(e,0)^m+a_i\) is a square in \(\Z_p\). Indeed divide
by \(a_i\) and lift the square root near one, using
\(m-v_p(a_i)>2v_p(2)\). For larger \(p\) use the
character estimate above with \(k=6\) and lift the two
unit square roots. These arguments even give solutions
with \(x\) a square locally, by taking \(k=12\) at
the larger primes.
\end{proof}

\begin{example}
We illustrate just the prime selection at the smaller
constants \(C=100,A=10\) and input \(e=1\). Here
\(s=(200+w^4)^3+10(200+w^4)+w^2\). Direct reduction
gives the following values. The two character columns
are powers with exponent \((p-1)/101\) modulo \(p\).
\[
\begin{array}{r|r|r|r|r|r|r}
 a_i&p&w&s\bmod p&2^{(p-1)/101}&3^{(p-1)/101}
                                    &D_i(s)/p\bmod p\\\hline
 1&607&6&581&64&122&373\\
 4&64439&2783&19731&1&47041&32564
\end{array}
\]
For instance \(581^{101}\equiv-1\bmod607\) and neither
\(64^2\) nor \(122^2\) is one modulo \(607\). Thus the
two tests distinguish the first label and then the
second. These small primes illustrate the congruences
only. They do not meet \eqref{eq:large103}.
\end{example}

\begin{corollary}\label{cor:universal103}
Under the same height input one can fix a single \(L\)
such that every computably enumerable subset of \(\Z\)
is definable on \(\mathcal O_L\) by an integer polynomial
with two existential variables. At integer inputs the
same representations work simultaneously over every
ring between \(\mathcal O_L\) and \(L\). For three or
four variables one can use smooth geometrically integral
affine hypersurfaces with points at every completion and
integral points over all \(\Z_p\). In each arity one can count the distinct outputs of a
program by the number of distinct first coordinates in
arity two, or of distinct values of a sum of squares in
arities three and four. In arity two one may instead require
each fibre at an ordinary input to contain either zero
or precisely four points and still have undecidable
existence.
\end{corollary}
\begin{proof}
Enumerate all computably enumerable relations
\(W_j\subseteq\Z\times\mathbb N\) and use
\[
 \mathcal D=\big\{(2^j(2a+1),k):(a,k)\in W_j\big\}.
\]
These codes are disjoint for distinct \(j\), including
negative inputs. For any given set use the relation
printing just zero on acceptance. Substitute \(2^j(2a+1)\)
in the theorem. If this code of \(a\in\mathcal O_L\)
is an ordinary integer then \(a\in\Q\cap\mathcal O_L=\Z\).
The separate conclusion for integer inputs follows by
inclusion of the point sets. Choosing the relation of
distinct outputs instead gives the indicated counts.

For arity \(k+1\), \(k=2,3\), substitute
\(x=z_1^2+\cdots+z_k^2\). The counted values are now
those of this sum. All the required lifts exist with
\(z_1=w\) and the other \(z_i\) zero. Local lifts exist
by the same square observation. The substitution is
smooth away from the origin in the \(z_i\), and at the
origin the derivative in \(Y\) is nonzero by the
discriminant. Over an algebraic closure replace the
first two squares by a product \(UV\). In the coordinate
ring of the integral plane curve, with any remaining
\(z_i\) adjoined freely, the equation becomes
\[
                   UV=x-\sum_{i=3}^k z_i^2 .
\]
Its right hand side is nonzero as an element of that
domain. The quotient embeds into the Laurent polynomial
ring obtained by inverting \(U\), by reducing mixed
monomials with the relation. This proves geometric
integrality.
\end{proof}

For this field the univariate problem over either domain
is decidable by testing the finitely many roots in
\(\overline{\Q}\), handling the zero polynomial separately.
The constructions concern an infinite algebraic extension.
They do not imply undecidability for any specified finite
layer or for the ordinary integers in these arities.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}